\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,top=.87in,bottom=.9in]{geometry}
\usepackage{amsmath,amssymb,graphicx,booktabs}
\graphicspath{{figures/}}
\usepackage[font=small,tableposition=top]{caption}
\usepackage{hyperref}
\hypersetup{
  hidelinks,
  pdftitle={Identical Modular Coils for a Quasi-Isodynamic Stellarator},
  pdfauthor={Charles C. Norton},
  pdfsubject={Stellarator coil design},
  pdfkeywords={stellarators, modular coils, quasi-isodynamicity}
}
\renewcommand{\arraystretch}{1.07}

\makeatletter
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}{1.4ex \@plus .4ex \@minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\makeatother
\newcommand{\J}{\mathcal J}
\newcommand{\dd}{\mathrm{d}}

\title{Identical Modular Coils for a Quasi-Isodynamic Stellarator}
\author{Charles C. Norton}
\date{}

\begin{document}
\maketitle

\begin{abstract}
The modular coils of optimized stellarators have several shapes, and each shape requires its own winding form, tooling and qualification. We present the first quasi-isodynamic configuration with modular coils of a single shape. It has three field periods and 24 identical coils. The elongated plasma cross-section rotates by a quarter turn between the maximum and the minimum of the field strength, and the coils follow this rotation through their orientation. The configuration combines a low effective ripple with a magnetic well and a small bootstrap current, tolerates errors of a few millimeters in the placement of the coils, and retains its closed contours of field strength at finite pressure. All coils can be wound on one form and are interchangeable, which considerably simplifies manufacture.
\end{abstract}

\section{Introduction}
The magnetic field of a stellarator can be produced by a set of nonplanar modular coils~\cite{wobig}. The Interchangeable Module Stellarator, the first modular stellarator to be built, had 21 coils of two shapes~\cite{ims}. A reactor study of 1983 was based on 36 identical modular coils that differ only in their orientation~\cite{miller}. The coils of optimized stellarators have several shapes. The 50 nonplanar coils of Wendelstein 7-X have five distinct shapes and were manufactured with specialized winding devices to tolerances of about 1~mm~\cite{rummel,pedersen}. The designs of the Stellaris power plant and of the Infinity Two pilot plant each have 48 modular coils of six distinct shapes~\cite{stellaris,infinity}. The Helios design, which is quasi-axisymmetric, uses only planar coils, 12 around the plasma and 324 smaller ones~\cite{helios}. Each shape requires its own winding form, tooling and qualification, so a smaller number of shapes simplifies manufacture and favors series production.

In a quasi-isodynamic (QI) field all contours of field strength close poloidally and the bounce-averaged radial drift of trapped particles vanishes~\cite{cary,goodman}. QI configurations can confine energetic particles well and carry little bootstrap current~\cite{helander,squid}. Several approaches to simpler coils for such fields have been reported. Plunk et al.\ obtained a QI figure-8 stellarator with 64 planar coils of two shapes~\cite{figure8}. Yamaguchi showed that continuous helical coils can produce a field with QI characteristics~\cite{yamaguchi}. Feng et al.\ proposed two magnetic mirrors linked by half-tori, with circular coils of one radius and a field that has a magnetic hill and that they describe as quasi-omnigenous~\cite{feng}. Its successor has a magnetic well and uses coils of several shapes~\cite{qiu}. Suzuki et al.\ combined sixteen tilted square coils of one size with three pairs of axisymmetric poloidal field coils and describe the field, in which the mirror term dominates, as similar to that of a QI configuration~\cite{suzuki}. Jorge, Giuliani and Loizu optimized configurations with one modular coil per half period, and therefore a single coil shape. One of these is quasi-axisymmetric and none is QI, but the authors note that a QI target could be added to the optimization~\cite{jorge}. The Polaris experiment uses six identical circular coils. Almost all of its contours of field strength close poloidally, but its authors describe the configuration as far from QI~\cite{polaris}.

Here we present a QI configuration with three field periods and 24 identical modular coils. We describe the coils and the field, and consider manufacture, coil errors and finite pressure.

\section{Coils and equilibrium}\label{sec:coil}
The centerline of the coil is described by eight Fourier harmonics,
\begin{equation}
 \boldsymbol\gamma(t)=\sum_{m=1}^8(\mathbf c_m\cos mt+\mathbf d_m\sin mt),\label{eq:coil}
\end{equation}
in local Cartesian coordinates. Each half period contains four copies of this coil, each defined by a center and a rotation. Stellarator symmetry, a rotation by $180^\circ$ about a horizontal axis combined with a reversal of the current, generates the second half of the period, and rotations by $120^\circ$ about the vertical axis generate the other two periods (Fig.~\ref{fig:assembly}). All 24 coils are related by proper rotations and translations, so they have the same handedness and can be wound on a common form. Three of the four coils of a half period carry the same current to within 0.01\%, and the current of the fourth, which is closest to the minimum of the field strength, is 7.6\% smaller. Two circuits are therefore sufficient, one with 18 coils in series and one with six.

\begin{figure}[t]
  \centering
  \includegraphics[width=.92\linewidth]{assembly.pdf}
  \caption{The 24 coils and the plasma boundary, colored by field strength for a mean coil current of 1 MA. The four coils of one half period are shown in copper. Right: centerline of the coil in its principal axes.}
  \label{fig:assembly}
\end{figure}

The configuration is described by 75 parameters, 48 for the coil shape, 24 for the four placements and 3 for the ratios of the currents, of which 71 are independent, because the origin of $t$ and the orientation of the local axes are arbitrary. They are listed in Appendix~\ref{sec:data}.

The parameters were determined by a single-stage optimization of the coils and the plasma. The variables are the shape of the coil, the four placements, the ratios of the currents and the distance of the plasma boundary from the magnetic axis. No plasma shape is prescribed. For each set of coils the field lines are traced, and the boundary is the flux surface at this distance. The optimization reduces the effective ripple, the spread of the bounce action, the loss of fast particles and the bootstrap current, and increases the fraction of poloidally closed contours, the magnetic well and the stability thresholds. It takes into account the curvature of the coil, its deviation from a plane, the distances between the coils and from the coils to the plasma, and the forces on the coils. Because the coils share one shape, the field along the magnetic axis is shaped by their positions, orientations and currents.

Table~\ref{tab:geometry} gives the main dimensions as computed and at reactor scale, which is defined here by a plasma volume of $1000\,\mathrm{m}^3$ and a mean coil current of 21.5~MA. The volume-averaged field strength is then 5.9~T. This scale is a standard size for the comparison of configurations. In units of the minor radius, the minimum distance between the coils is 0.65 and the minimum distance between the coils and the plasma is 1.05. The maximum curvature of the coil times the minor radius is 1.23. The corresponding values of two recent QI configurations with five coil shapes are 0.49, 0.87 and 2.03~\cite{squid} and 1.02, 0.99 and 0.81~\cite{gil}. The first of these confines all alpha particles born at half the minor radius for 0.2~s, and its bootstrap current at reactor scale is about 15~kA.

At reactor scale a square winding pack with a current density of $50\,\mathrm{A/mm^2}$ has sides of 0.66~m. The field at its surface is at most 17.6~T, which requires a high-temperature superconductor. When every pack keeps one side toward the normal of the mean plane of its coil, neighboring packs are at least 0.35~m apart, so the casing of each can be up to 0.17~m thick. The field of the other coils exerts a force of at most 100~MN/m on a coil, and with the coil's own field included~\cite{selfforce} the force is at most 136~MN/m.

\begin{table}[t]
  \centering
  \caption{Dimensions of the configuration, as computed and at reactor scale.}
  \label{tab:geometry}
  \small
  \begin{tabular}{lrr}
\toprule
 & As computed & Reactor scale\\
\midrule
Mean coil current (MA) & 1 & 21.5\\
Major radius (m) & 4.145 & 15.33\\
Minor radius (m) & 0.491 & 1.82\\
Aspect ratio & 8.43 & 8.43\\
Rotational transform, axis and boundary & 0.942, 0.869 & 0.942, 0.869\\
Field strength on axis, minimum and maximum (T) & 0.830, 1.179 & 4.83, 6.85\\
Coil length (m) & 10.54 & 39.0\\
Maximum deviation of the coil from a plane (m) & 0.519 & 1.92\\
Minimum radius of curvature of the coil (m) & 0.399 & 1.48\\
Minimum distance between coils (m) & 0.320 & 1.18\\
Minimum distance between coil and plasma (m) & 0.517 & 1.91\\
\bottomrule
  \end{tabular}
\end{table}

The field of the coils is evaluated with SIMSOPT~\cite{simsopt}, and its field lines are traced to find the flux surfaces. The plasma boundary is the flux surface through a point 0.150~m outboard of the magnetic axis at $\phi=0$, where the cross-section is elongated vertically. The equilibrium inside this surface is computed with VMEC++~\cite{vmecpp}. On the boundary the component of the coil field normal to the surface is $2.4\times10^{-4}$ of the field strength in the root mean square and $1.9\times10^{-3}$ at most.

The rotational transform decreases from 0.942 on the axis to 0.869 at the boundary. It passes $9/10$, a resonance of the three-period configuration, at $s=0.54$, where the island chain in the field of the coils is at most 1.7\% of the minor radius wide. The island chain of the resonance $6/7$ lies outside the plasma (Fig.~\ref{fig:edge}a,b). Its center is 1.90~cm and its inner edge 0.7~cm from the boundary, or 7.0 and 2.7~cm at reactor scale.

\section{Orientation of the coils along the magnetic axis}\label{sec:why}
In the plane normal to the magnetic axis the plasma cross-section has an elongation of 5.0 at the maximum of the field strength and 2.1 at the minimum. Its major axis rotates by $90^\circ$ over the half period between them, from vertical to horizontal.

Figure~\ref{fig:around} shows the four coils of a half period together with the plasma cross-section at each coil. The coil has an elongation of 1.5. At the four positions its major axis makes angles of $91^\circ$, $63^\circ$, $42^\circ$ and $24^\circ$ with the horizontal, and the major axis of the plasma cross-section makes angles of $76^\circ$, $49^\circ$, $32^\circ$ and $12^\circ$ (Fig.~\ref{fig:follow}b). The coil angles exceed those of the plasma by 10 to 15 degrees. The normals of the coils are within $10^\circ$ of the direction of the magnetic axis, and their centers lie within 0.19~m of it. The orientation of the coils follows the rotation of the cross-section, and the shape of the coil does not change.

\begin{figure}[t]
  \centering
  \includegraphics[width=.94\linewidth]{around.pdf}
  \caption{The four coils of a half period (copper) and the plasma cross-section at each of them (teal), projected on the plane normal to the magnetic axis. Dashed lines show the major axes.}
  \label{fig:around}
\end{figure}

\begin{figure}[t]
  \centering
  \includegraphics[width=.94\linewidth]{follow.pdf}
  \caption{Half a field period, from the maximum to the minimum of the field strength. (a) Field strength on the magnetic axis and curvature of the axis. Dotted lines mark the positions of the four coils. (b) Angle between the major axis and the horizontal for the plasma cross-section and for the coils.}
  \label{fig:follow}
\end{figure}

The field strength on the axis decreases from 1.18 to 0.83~T over the half period (Fig.~\ref{fig:follow}a). In an exactly QI field the curvature of the magnetic axis vanishes at the extrema of the field strength~\cite{plunk}. Around the minimum, over the last 30\% of the half period, the curvature remains below 0.112~$\mathrm m^{-1}$, less than one quarter of its maximum. At the maximum of the field strength it is 0.26~$\mathrm m^{-1}$.

\section{Structure of the field}\label{sec:qi}
\subsection{Contours of field strength}
The contours of $B$ are examined on three flux surfaces of the vacuum equilibrium, at normalized toroidal flux $s=0.51$, 0.75 and 0.99. At 1000 levels between the minimum and the maximum of $B$, they are classified by the number of poloidal and toroidal turns they make before closing (Fig.~\ref{fig:winding}). Poloidally closed contours exist over 78, 69 and 60\% of the range of $B$ (Table~\ref{tab:quality}). At 73, 61 and 45\% of the levels every contour closes poloidally. At the other levels with a poloidally closed contour, additional contours close locally around secondary extrema of $B$, and at the remaining levels all contours close locally. About four fifths of these levels lie at the upper end of the range, around the maxima of $B$. No contour closes toroidally or helically.

\begin{figure}[t]
  \centering
  \includegraphics[width=.94\linewidth]{winding.pdf}
  \caption{Contours of field strength over one of the $N_{\mathrm{fp}}=3$ field periods on three flux surfaces, classified by the way they close. The strip below each panel shows the classification at 1000 levels from the minimum ($q=0$) to the maximum ($q=1$) of $B$.}
  \label{fig:winding}
\end{figure}

\begin{table}[t]
  \centering
  \caption{Measures of quasi-isodynamicity in vacuum. The first two rows are fractions of the range of field strength.}
  \label{tab:quality}
  \small
  \begin{tabular}{lrrr}
\toprule
 & $s=0.51$ & $s=0.75$ & $s=0.99$\\
\midrule
Levels with a poloidally closed contour & 0.776 & 0.690 & 0.604\\
Levels with only poloidally closed contours & 0.730 & 0.614 & 0.449\\
Spread of the action at a quarter of the well depth (\%) & 5.13 & 4.26 & 4.47\\
Effective ripple (\%) & 0.66 & 1.00 & 1.47\\
\bottomrule
  \end{tabular}
\end{table}

The field is also compared with the exactly QI field that is constructed from it by stretching every well to the full range of $B$ and replacing the bounce distances by their mean over the field lines~\cite{goodman}. The root-mean-square difference between the two is 6, 12 and 17\% of the range of $B$ at $s=0.11$, 0.49 and 0.89. The vacuum field of the high-mirror configuration of Wendelstein 7-X, which is also described as QI~\cite{stellaris,suzuki}, has poloidally closed contours over 33, 27 and 23\% of the range of $B$ on the surfaces of Table~\ref{tab:quality}. QI configurations with five coil shapes~\cite{squid,gil} are closer to an exactly QI field.

\subsection{Bounce action and effective ripple}
In a QI field the action of trapped particles,
\begin{equation}
 \J=\int_{\ell_1}^{\ell_2}\sqrt{1-B/B_*}\,\dd\ell,\label{eq:action}
\end{equation}
is also constant on each flux surface, and their bounce-averaged radial drift vanishes~\cite{cary}. Here $B_*$ is the field strength at the bounce points. The depth of these points in the well is $q=(B_*-B_{\min})/(B_{\max}-B_{\min})$, with the extrema of $B$ on the surface. We evaluate $\J$ on 128 field lines per surface and define its spread as the difference between its maximum and minimum divided by its mean. For particles that bounce at a quarter of the well depth ($q=0.25$) the spread is 5.1, 4.3 and 4.5\% on the three surfaces (Fig.~\ref{fig:action}a). At depths between 0.25 and 0.45 it is below 10\% in most of the plasma (Fig.~\ref{fig:action}b). Near the bottom of the well the field has additional shallow minima and the spread is larger. Above a depth of 0.6 every field line has a single complete well only at $s<0.3$.

\begin{figure}[t]
  \centering
  \includegraphics[width=.94\linewidth]{action.pdf}
  \caption{Bounce action in the vacuum field. (a) Action at a quarter of the well depth as a function of the field-line label, normalized to its mean. (b) Spread of the action as a function of toroidal flux and depth. In the gray region at least one field line has no single complete well. The dashed line marks a quarter of the well depth.}
  \label{fig:action}
\end{figure}

The effective ripple $\epsilon_{\mathrm{eff}}$ determines neoclassical transport at low collisionality, which is proportional to $\epsilon_{\mathrm{eff}}^{3/2}$~\cite{nemov}. It is 0.66, 1.00 and 1.47\% on the three surfaces.

\section{Manufacture and coil errors}\label{sec:make}
All 24 coils can be wound on one form with one set of tooling, and the qualification of the first coil applies to the others. The coils are interchangeable between positions, with the current leads exchanged in the second half of each period, so one spare coil can replace any of them. The two halves of a period are related by a rotation and not by a reflection, so a cased coil fits both together with its leads and coolant ports. The orientation of the coil in the poloidal plane differs by up to $67^\circ$ between the four positions of a half period. The leads and ports therefore lie at a different poloidal angle in each of them, and the supports and external connections differ. A casing designed for the highest load can be the same for all coils.

The currents of the four positions could also be made equal, and all coils could then be connected in series. With the same current in all 24 coils, and the boundary at the flux surface with the same rotational transform, poloidally closed contours exist over 77, 68 and 60\% of the range of field strength, and the loss of alpha particles within 1~ms (Section~\ref{sec:limits}) changes by less than one percentage point. The plasma volume is 12\% smaller, and the ballooning thresholds at $s=0.81$ and 0.49 are 2.0 and 2.6\% instead of 2.1 and 2.8\%. The effective ripple is 0.62, 0.87 and 1.22\% on the three surfaces of Table~\ref{tab:quality}. On surfaces of the same size it differs from that with separate currents by at most 0.04 percentage points.

These results are for currents on the centerlines of the coils. With the currents distributed over the winding packs the rotational transform is larger by at most 0.008 and the effective ripple by at most 0.03 percentage points, and the loss of alpha particles within 1~ms is unchanged.

Most of the coil can be wound under tension. Projected on its mean plane, the coil is convex over 92\% of its length, and along this part the tension presses the conductor onto a form whose surface is perpendicular to the plane. At reactor scale the concave part has a radius of curvature of at least 10.5~m, the torsion of the centerline is 0.98~$\mathrm m^{-1}$ in the root mean square with a peak of 12.7~$\mathrm m^{-1}$ where the curvature nearly vanishes, and a winding pack that keeps one side toward the normal of the mean plane twists by at most 0.40~rad/m.

Three kinds of coil error are considered. In the first, each coil is displaced and tilted at random, with standard deviations of 1, 2 or 3~mm for each component of the displacement and 1, 2 or 3~mrad for the rotations about its three principal axes. At reactor scale the displacements correspond to 4, 7 and 11~mm. The effective ripple, evaluated here directly in the field of the coils, is 1.46\% at $s=0.99$ without errors, compared with 1.47\% in the equilibrium (Table~\ref{tab:errors}). The mean changes by at most 0.08 percentage points, while the largest value grows from 1.62 to 1.91\%. These errors break the threefold symmetry and open islands inside the plasma, the widest at $7/8$. Their width, estimated from the resonant field of the errors, is at most 4\% of the minor radius for errors of 1~mm and 7\% for 3~mm. Field lines traced in all samples lie on nested surfaces over at least 80\% of the plasma cross-section, and over about 90\% in the median.

In the second, the winding form is in error and all 24 coils share the same deviation. The symmetry of the field is preserved, and the rotational transform at $s=0.99$ changes by up to 0.004, 0.007 and 0.011 for root-mean-square errors of 1, 2 and 3~mm. In five of the 64 samples with errors of 2 and 3~mm the island chain at $6/7$ moves inside the boundary. Such an error can be measured on the first coil. In the third, every coil has a shape error of its own with the same distribution, which affects the ripple as little as the errors of the placement.

Fast particles are not sensitive to these errors. In the field of the coils 15.2\% of the alpha particles born at $s=0.25$ are lost within 1~ms, and 15.3 to 15.6\% with placement errors of 3~mm in seven samples.

\begin{table}[t]
  \centering
  \caption{Effective ripple at $s=0.99$ (\%) with coil errors, for 32 samples of each size: independent errors of the placement of each coil, an error of the winding form common to all coils, and independent errors of the shape of each coil. The largest change of the rotational transform is $|\Delta\iota|$. Without errors the ripple is 1.46\%.}
  \label{tab:errors}
  \small
  \setlength{\tabcolsep}{6pt}
  \begin{tabular}{rrrrrrrrr}
\toprule
\multicolumn{2}{c}{Error (mm)} & \multicolumn{2}{c}{Placement} & \multicolumn{3}{c}{Winding form} & \multicolumn{2}{c}{Shape of each coil}\\
As computed & Reactor scale & Mean & Maximum & Mean & Maximum & $|\Delta\iota|$ & Mean & Maximum\\
\midrule
1 & 4 & 1.45 & 1.62 & 1.46 & 1.48 & 0.004 & 1.46 & 1.54\\
2 & 7 & 1.42 & 1.74 & 1.46 & 1.51 & 0.007 & 1.46 & 1.64\\
3 & 11 & 1.38 & 1.91 & 1.48 & 1.58 & 0.011 & 1.46 & 1.75\\
\bottomrule
  \end{tabular}
\end{table}

\section{Finite pressure, fast particles and bootstrap current}\label{sec:limits}
\paragraph{Finite pressure.} Equilibria at finite pressure are computed with a fixed boundary, zero net current and a pressure profile linear in $s$. The magnetic well is 1.1\% in vacuum and deepens with pressure. The Mercier criterion is satisfied on all surfaces examined, from $s=0.25$ to 0.96, for volume-averaged $\beta$ between 0.5\% and 3.7\%. Without net current, infinite-$n$ ideal ballooning modes~\cite{gaur} become unstable at $\beta=2.10\%$ at $\rho=\sqrt s=0.9$, at 2.82\% at $\rho=0.7$, at 3.81\% at $\rho=0.5$ and, nearer to the boundary, at 1.87\% at $\rho=0.95$. With the bootstrap current given below and the same fixed boundary the thresholds are 1.70\% at $\rho=0.95$, 1.70\% at $\rho=0.9$ and 2.85\% at $\rho=0.7$. The total current is small, but the threshold depends on the local current density, which is high near $\rho=0.9$ and changes sign near $\rho=0.7$. The most unstable mode has its largest amplitude on the outboard side at the maximum of the field strength on the axis, where the flux surfaces lie closest together. Up to $\beta=2.9\%$ the fraction of poloidally closed contours and the effective ripple stay within 6\% of their vacuum values. The rotational transform at the boundary decreases from 0.869 in vacuum to 0.865 at $\beta=1.2\%$ and passes $6/7$ at $\beta=3.2\%$.

The equilibrium at $\beta=1.2\%$ was also computed with a free boundary in the field of the 24 coils, with the toroidal flux of the vacuum surface and the bootstrap current given below. At reactor scale the boundary moves by 6~cm in the root mean square and by 19~cm at most, and the magnetic axis by 11~cm. Figure~\ref{fig:edge} and Table~\ref{tab:free} compare this equilibrium with the vacuum field and the fixed boundary. The poloidally closed contours are retained, and the effective ripple is at most 5\% larger than in vacuum. The rotational transform differs from that in vacuum by at most 0.023, to which the current contributes at most 0.019. The resonance $9/10$ moves from $s=0.54$ to 0.69. Ballooning modes are stable on the four surfaces examined, and their threshold is $\beta=1.64\%$ at $\rho=0.95$. The Mercier criterion is satisfied from $s=0.25$ to 0.96. Free-boundary equilibria were also computed from $\beta=0.3\%$ to 1.9\% with the current at $\beta=1.86\%$ scaled in proportion to the pressure. The Mercier criterion is satisfied on all surfaces from $\beta=0.6\%$ upward, and at 0.3\% on all but the innermost one, at $s=0.26$, where its value is smaller than the numerical error. At the highest pressure the effective ripple is at most 1.60\%, and the rotational transform at the boundary is 0.858, so the island chain at $6/7$ then lies at the edge of the plasma.

\begin{figure}[t]
  \centering
  \includegraphics[width=.98\linewidth]{edge.pdf}
  \caption{Free-boundary equilibrium at $\beta=1.2\%$ with the bootstrap current. (a, b) Field lines of the vacuum field (dots), and plasma boundary, magnetic axis (crosses) and centers of the $6/7$ island chain (circles) in vacuum (gray) and with the free boundary (teal), at $\phi=0$ and $\phi=60^\circ$ and at reactor scale. (c) Rotational transform for $s>0.05$.}
  \label{fig:edge}
\end{figure}

\begin{table}[t]
  \centering
  \caption{Vacuum field, and equilibria at $\beta=1.2\%$ with a fixed boundary and no net current and with a free boundary and the bootstrap current. Ripple and closed contours are given on the three surfaces of Table~\ref{tab:quality}, and distances from the plasma boundary and losses at reactor scale.}
  \label{tab:free}
  \small
  \setlength{\tabcolsep}{7pt}
  \begin{tabular}{lrrr}
\toprule
 & Vacuum & Fixed boundary & Free boundary\\
\midrule
Effective ripple (\%) & 0.66, 1.00, 1.47 & 0.69, 0.97, 1.41 & 0.69, 1.04, 1.54\\
Poloidally closed contours (\%) & 78, 69, 60 & 78, 69, 60 & 79, 69, 59\\
Rotational transform, axis and boundary & 0.942, 0.869 & 0.942, 0.865 & 0.958, 0.865\\
Distance of the centers of the $6/7$ islands (cm) & 7.0 & -- & 5.7\\
Distance of the nearest coil (m) & 1.91 & 1.91 & 1.92\\
Alpha particles lost within 1~ms (\%) & 15.5 & 11.9 & 12.6\\
\bottomrule
  \end{tabular}
\end{table}

A decrease of the action with radius at fixed $B_*$, the maximum-$\J$ property, is favorable for fast-particle confinement and stability~\cite{maxj}. The action decreases with radius for 18\% of the trapped particles in vacuum and for 84\% at $\beta=1.2\%$.

\paragraph{Fast particles.} The full orbits of 30,720 alpha particles born at $s=0.25$ are followed without collisions in the equilibrium at $\beta=1.2\%$ and reactor scale. After 1~ms, 11.9\% of the particles are lost, all of them trapped, and after 0.2~s about 19\%. After 1~ms the loss fraction is 12\% for particles that bounce in the lowest third of the well, 4\% in the middle third and 55\% in the highest third. In the middle third the contours of field strength close poloidally on all three surfaces of Table~\ref{tab:quality} and the bounce action varies little between field lines (Fig.~\ref{fig:action}b), so trapped particles are well confined there. The highest third contains more than four fifths of the levels without a poloidally closed contour, and 87\% of the lost particles bounce there.

The energy that alpha particles carry to the wall before thermalization is computed in the free-boundary equilibrium, with the profiles given below. The particles are born in proportion to the deuterium--tritium reaction rate~\cite{bosch}, and Coulomb collisions slow them down and scatter them. The fusion power is 0.28~GW. A wall 0.3~m outside the plasma boundary is reached by 62\% of the particles, which carry 43\% of the energy, 20\% within the first 5~ms.

\paragraph{Bootstrap current.} The bootstrap current is computed from the drift-kinetic equation of SFINCS~\cite{sfincs} at reactor scale for a density proportional to $(1-s)^{0.4}$ and a temperature proportional to $(1-s)^{0.6}$, with 8~keV at $s=0.5$. The ambipolar radial electric field is negative at all radii, which corresponds to the ion root. At $\beta=1.2\%$ the density at $s=0.5$ is $0.65\times10^{20}\,\mathrm m^{-3}$. The currents inside and outside $s=0.55$, 76 and 68~kA, flow in opposite directions and nearly cancel. The total current is 8~kA, and 10~kA in the free-boundary equilibrium. At $\beta=1.86\%$ and $10^{20}\,\mathrm m^{-3}$ it is 4~kA. The cancellation depends on the profiles. For the same pressure at $\beta=1.2\%$ the total is 93~kA with a uniform density and 38~kA in the opposite direction with a density proportional to $(1-s)^{0.7}$. These currents change the rotational transform at the boundary by 0.009 and $-0.005$. Reducing the current of the fourth coil by about 7\% compensates the second change.

\section{Conclusions}
We have presented a QI configuration with three field periods and 24 identical modular coils. The coils follow the rotation of the plasma cross-section through their orientation, which allows them to have the same shape, and their currents lie within 6\% of their mean. Contours of field strength close poloidally over 60 to 78\% of its range, the bounce action at a quarter of the well depth varies by 4 to 5\% between field lines, and the effective ripple is 0.7 to 1.5\%. The minimum distance between the coils and the plasma is 1.05 minor radii. At $\beta=1.2\%$ the free-boundary equilibrium with its bootstrap current, about 10~kA at reactor scale, retains the closed contours, satisfies the Mercier criterion and lies below the ballooning threshold of 1.64\%.

With a major radius of 4.1~m and a field of about 1~T, the configuration as computed has the size of present experiments, which do not depend on the confinement of alpha particles. It has a magnetic well and a low effective ripple in vacuum and an island chain outside the plasma for an island divertor, and the action decreases with radius for 18\% of the trapped particles in vacuum and for 84\% at $\beta=1.2\%$.

A power plant requires a smaller loss of alpha particles. At reactor scale and $\beta=1.2\%$ about 12\% of those born at $s=0.25$ are lost within 1~ms, and 43\% of the alpha-particle energy reaches the wall. Most of the lost particles bounce near the maximum of the field strength, and the most unstable ballooning mode has its largest amplitude there, where the magnetic axis is curved.

QI stellarators with modular coils have so far required several coil shapes. A single shape reduces the tooling, the qualification and the number of spare coils, above all in an experiment, where the tooling for each shape serves only a few coils, and while nonplanar coils are expensive to manufacture. As automated manufacturing lowers the cost of additional shapes, configurations with several shapes may again be preferred for the freedom they give in shaping the field.

\appendix
\small
\setlength{\intextsep}{8pt plus 2pt minus 2pt}
\section{Coil data}\label{sec:data}
Tables~\ref{tab:coeff} and~\ref{tab:frames} give the coefficients of Eq.~(\ref{eq:coil}) and the placements. The components of $\boldsymbol\gamma$ refer to the basis $(\mathbf a_i,\ \mathbf n_i\times\mathbf a_i,\ \mathbf n_i)$ of placement $i$, with origin at $\mathbf C_i$. These are not the principal axes of the coil. The angle between $\mathbf n_i$ and the normal of the mean plane is $34^\circ$. The four coils carry 1.019315, 1.019362, 1.019393 and 0.941931 times their mean current of 1~MA in the direction of increasing $t$. The rotation $\mathrm{diag}(1,-1,-1)$ with reversed currents and rotations by $\pm120^\circ$ about the vertical axis generate the other 20 coils.

\begin{table}[htbp]
  \setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1}
  \begin{minipage}[t]{.44\linewidth}
  \centering
  \caption{Fourier coefficients of the coil (m).}
  \label{tab:coeff}
  \footnotesize
  \begin{tabular}{@{}crrr@{}}
\toprule
 & Along $\mathbf a_i$ & Along $\mathbf n_i\times\mathbf a_i$ & Along $\mathbf n_i$\\
\midrule
$\mathbf c_1$ & 1.236804194 & 0.524812018 & $-0.837329511$\\
$\mathbf d_1$ & $-0.026875913$ & 1.412684735 & $-0.224156097$\\
$\mathbf c_2$ & $-0.112138961$ & 0.265530005 & $-0.166720055$\\
$\mathbf d_2$ & 0.011228851 & 0.093702792 & 0.351743709\\
$\mathbf c_3$ & 0.002619269 & 0.011572652 & $-0.113318327$\\
$\mathbf d_3$ & $-0.006104336$ & 0.033933357 & $-0.041610553$\\
$\mathbf c_4$ & 0.013929735 & 0.021102976 & 0.052185353\\
$\mathbf d_4$ & $-0.012937883$ & 0.002941742 & 0.035446145\\
$\mathbf c_5$ & $-0.020006894$ & $-0.022007384$ & $-0.000343778$\\
$\mathbf d_5$ & $-0.001769377$ & $-0.016475443$ & $-0.031468221$\\
$\mathbf c_6$ & 0.003555420 & 0.001609238 & 0.030970101\\
$\mathbf d_6$ & $-0.004524815$ & $-0.010797852$ & 0.012445409\\
$\mathbf c_7$ & 0.011306878 & $-0.005421427$ & 0.004446599\\
$\mathbf d_7$ & 0.006157304 & $-0.000009012$ & 0.005711430\\
$\mathbf c_8$ & 0.000061764 & 0.006406230 & 0.014615369\\
$\mathbf d_8$ & $-0.001539243$ & 0.002602316 & 0.013261611\\
\bottomrule
  \end{tabular}
  \end{minipage}\hfill
  \begin{minipage}[t]{.53\linewidth}
  \centering
  \caption{Centers (m) and unit vectors of the four coils of a half period.}
  \label{tab:frames}
  \footnotesize
  \begin{tabular}{@{}crrr@{}}
\toprule
 & $x$ & $y$ & $z$\\
\midrule
$\mathbf C_1$ & 4.888162317403 & 0.416611359374 & 0.441175758306\\
$\mathbf a_1$ & 0.596345561075 & 0.743135479116 & $-0.303515455068$\\
$\mathbf n_1$ & $-0.303972103733$ & 0.559003842872 & 0.771437401094\\
\addlinespace
$\mathbf C_2$ & 4.425970632054 & 1.522279543580 & 0.686944273938\\
$\mathbf a_2$ & 0.384840210763 & 0.919100449198 & $-0.084571723791$\\
$\mathbf n_2$ & $-0.827107699426$ & 0.384078998691 & 0.410336662163\\
\addlinespace
$\mathbf C_3$ & 3.642389880746 & 2.240471180226 & 0.824352555541\\
$\mathbf a_3$ & 0.125020912011 & 0.986209490884 & 0.108446353790\\
$\mathbf n_3$ & $-0.991262364083$ & 0.128793363982 & $-0.028481484291$\\
\addlinespace
$\mathbf C_4$ & 2.426854318479 & 2.913314280665 & 0.084247829117\\
$\mathbf a_4$ & $-0.146670950351$ & 0.950751065986 & 0.273056849116\\
$\mathbf n_4$ & $-0.957067126541$ & $-0.066624167628$ & $-0.282105894271$\\
\bottomrule
  \end{tabular}
  \end{minipage}
\end{table}

\section{Numerical methods}\label{sec:methods}
\paragraph{Field and equilibrium.} The field of the coils is computed from the Biot--Savart law with 64 quadrature points per coil. Field lines are integrated with a fourth-order Runge--Kutta method in 96 steps per period. The boundary is fitted to a field line started 0.15020~m outboard of the magnetic axis at $\phi=0$ and followed for 120 field periods, with a maximum error of 1.54~mm. VMEC++ 0.9.4 is run with poloidal mode numbers up to 11, toroidal mode numbers up to 20 per field period, 51 flux surfaces, a force tolerance of $10^{-12}$ and zero net current. The magnetic axis of the equilibrium agrees with the traced axis to 1.78~mm, and the rotational transform with the traced values on the axis and at the boundary to 0.0018. The width of the $9/10$ island chain is measured with field lines started along 24 rays from the axis and followed for 960 periods.

\paragraph{Free boundary.} The field of the plasma outside its boundary is obtained from the field on the boundary by the virtual casing principle. The field that the same calculation gives for an equilibrium with this boundary and without pressure and current, its numerical error, is subtracted. The displacement of the boundary has 94 harmonics, which Newton's method determines from the conditions that the normal component of the field of the coils and the plasma vanishes on the boundary and that the poloidal current agrees with that of the coils. The remaining normal component is 0.03\% of the field strength in the root mean square, compared with 0.02\% in vacuum. The island chain is located with field lines traced in the field of the coils and the plasma. The equilibrium has nested flux surfaces, so islands inside the plasma are not described.

\paragraph{Contours and action.} The field strength is evaluated on a grid of $512^2$ points per field period. Contour segments are joined across the periodic boundaries and classified by their net poloidal and toroidal turns. The action is computed in straight-field-line coordinates with 512 intervals along each field line. Its radial derivative is taken between neighboring surfaces, with the trapped particles weighted as in an isotropic distribution. The comparison with the QI field uses Boozer coordinates and 72 field lines per surface.

\paragraph{Effective ripple.} The effective ripple is computed as in Ref.~\cite{nemov} along a field line of 120 field periods with 192 steps per period and 1000 levels of field strength. The reference field is the maximum on the field line. For the equilibrium of Wendelstein 7-X distributed with the DESC code~\cite{desc} our implementation and that of DESC agree within 1\% at $s\le0.51$ and within 4\% up to $s=0.99$.

\paragraph{Coil errors.} The displacements and rotation angles are normally distributed. For each kind of error one set of 32 samples is drawn and scaled to the three sizes. For errors of the winding form the Fourier coefficients are changed at random in proportion to $1/m$ and normalized to the stated root-mean-square deviation along the coil. The effective ripple is evaluated on 16 field lines started between 0.138 and 0.151~m outboard of the magnetic axis and followed for 240 toroidal turns, each turn weighted by the part of the flux surface it represents. Its value at $s=0.99$ is taken from a quadratic fit to the field lines outside island chains. The gradient of the toroidal flux is the combination of two independent solutions of its evolution equation along the field line that shows no secular growth. Nested surfaces are identified with about 100 field lines followed for 500 toroidal turns. Lines whose rotational transform is rational or differs between their two halves are not counted. Orbits with coil errors start from the same 19,200 births and end at the undisturbed plasma boundary.

\paragraph{Coil loads.} The force per unit length is evaluated on the centerline of a coil. The coil's own field there is that of its centerline with the regularization of Ref.~\cite{selfforce} for a square cross-section. The field at the surface of a winding pack is computed with the current of the coil distributed over the square cross-section on a grid of filaments. The field with distributed currents is that of $4\times4$ filaments per coil.

\paragraph{Stability.} The equilibria have 49 or 51 flux surfaces. The ballooning thresholds and the free-boundary equilibria at $\beta=1.2$ and 1.9\% use poloidal mode numbers up to 19, and the free-boundary equilibria at the other pressures up to 15. With mode numbers up to 15 the thresholds change by at most 0.06 percentage points of $\beta$. The ballooning equation is solved on 16 field lines per surface over three toroidal turns with 600 points and 15 values of the ballooning angle. The threshold is the $\beta$ at which the largest eigenvalue reaches $10^{-4}$ in the normalization of Ref.~\cite{gaur}. For the same equilibrium of Wendelstein 7-X, at $\beta=2.0\%$, the largest eigenvalues at $\rho=0.5$, 0.7 and 0.9 agree with those of DESC within 0.1\%. The bootstrap current density is interpolated linearly in $\beta$ between 1.2 and 1.86\% and is proportional to $\beta$ outside this range.

\paragraph{Fast particles.} Particles are initialized uniformly in volume on $s=0.25$ and isotropically in velocity, with an energy of 3.52~MeV. The orbits are integrated with the Boris scheme and a time step of 1/16 of the gyroperiod at the maximum field strength. The magnetic field is interpolated with cubic B-splines between points 4~cm apart. For the orbits of 0.2~s the time step is half as long, which gives $3.6\times10^{8}$ steps, and the points are 1~cm apart. A particle is counted as lost when it crosses the plasma boundary. The guiding-center code SIMPLE~\cite{simple} loses 17.4\% of 1,021 particles in the same equilibrium within 0.2~s, with a statistical uncertainty of 1.2 percentage points. For the slowing down, 8,192 particles are born isotropically in a plasma with equal densities of deuterium and tritium and are followed until a tenth of their energy remains, with points 4~cm apart. The rates of slowing down and of pitch-angle scattering are those of a test particle in Maxwellian electrons, deuterium and tritium, and are applied every microsecond. The radial electric field is neglected. Between the plasma boundary and the wall the particles move in the field of the coils and the plasma. The statistical uncertainty of the energy carried to the wall is 0.5 percentage points.

\paragraph{Bootstrap current.} The drift-kinetic equation of Ref.~\cite{sfincs} for deuterium--tritium ions and electrons of equal density and temperature, with the linearized Fokker--Planck collision operator, is solved at 13 radii between $s=0.05$ and 0.97. The radial electric field satisfies ambipolarity at each radius. At $s=0.5$ it is $-13.2\,\mathrm{kV/m}$ at $\beta=1.2\%$ and $-14.5\,\mathrm{kV/m}$ at $\beta=1.86\%$. Both derivatives on the flux surface are spectral, on 25 poloidal and 81 toroidal points per field period, and the grid has 100 Legendre modes in pitch and 5 points in speed. An increase to 130 Legendre modes or to 7 points in speed changes the total current by less than 5~kA. On $21\times61$ points with 60 Legendre modes the current density at $s=0.5$ agrees with that of SFINCS within 0.4\%. The current in the free-boundary equilibrium, 10~kA, is computed on $21\times81$ points with 140 Legendre modes, for which the total current with the fixed boundary is 16~kA. The ratio $\langle\mathbf j\cdot\mathbf B\rangle/\langle B^2\rangle$ is interpolated linearly in $s$ and integrated over the toroidal flux.

\paragraph{Convergence.} Halving the resolution of the contour analysis changes the fractions in Table~\ref{tab:quality} by at most 0.002. Doubling the length of the field line changes the effective ripple by less than 2\%, and the means in Table~\ref{tab:errors} by at most 0.01 percentage points. Doubling the number of points along the field lines, or the number of field lines and angles, changes the ballooning threshold by less than 0.034 percentage points of $\beta$. Halving the time step changes the loss fraction of fast particles from 11.90 to 11.92\%. Halving the distance between the interpolation points changes the energy carried to the wall by less than 0.9 percentage points.

\clearpage
\enlargethispage{2\baselineskip}

\end{document}